\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\title{Prescribing Zero and One Missing Length on a Path}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
On a path with $n$ vertices we can put zero at any specified vertex and omit any one specified length from $1,\ldots,n$, using distinct labels from $0,\ldots,n$. For $n\ge10$ the two vertex classes can always be separated by a cut. We classify all smaller exceptions to separation. The construction joins permutations with one missing adjacent sum and uses finite certificates for its initial ranges.
\end{abstract}
A graceful labeling of an $n$-vertex tree uses the ranks $0,\ldots,n-1$ once each and realizes all lengths $1,\ldots,n-1$ as absolute edge differences \cite{rosa}. The classical path problem and its endpoint constraints are studied in \cite{cattell,barr}. The case of missing length $n$ returns the ordinary problem since the presence of zero excludes rank $n$. We address the simultaneous prescriptions in \cite{spare}, which also records earlier special cases. In a separated labeling the two classes occupy disjoint intervals, with unused ranks allowed.
\textbf{Theorem.} On a path of \(n\ge1\) vertices, prescribe any vertex \(i\) and any \(b\in[1,n]\). There is an injection into \([0,n]\) giving \(i\) label zero and using the differences \([1,n]\setminus\{b\}\) exactly once. For an interior vertex and \(n\ge10\), the two parity classes can in addition occupy opposite sides of one cut, with zero on the lower side.

This gives the path case of the question in Bruinooge's note, §3.4. The unused vertex label is free. If it equals \(b\), a new leaf at the prescribed vertex can take it. We do not assume that equality.

\subsection{Words and joins}

Number vertices from zero. A full word of size \(n\) is a permutation of \([0,n-1]\) whose adjacent sums are exactly \(1,3,\ldots,2n-3\). Its ends sum to \(n-1\), by summing the edge sums. We use the full endpoint construction. A prescribed start \(a\) works if \(0\le a<n\), \(2a\ne n-1\) unless \(n=1\), and \(a\) is even whenever \(n\) is odd.

Reversing the path and reflecting all the raw ranks are independent symmetries. At even order one can also interchange every consecutive pair \(2j,2j+1\) of ranks at once. Each edge has one end of each parity and retains its sum. At odd order the larger class consists of even indices, so the parity condition is necessary. Summing all the edge sums gives \(p_0+p_{n-1}=n-1\), proving the central endpoint exclusion.

Two orders starting at the same \(a\) concatenate by increasing the second by the size of the first. Indeed at a first size \(l\) the new edge sum is \((l-1-a)+(l+a)=2l-1\). For the endpoint test, reduce by reflection to \(2a<n-1\) except for the singleton. At even order reduce odd \(a\) to \(a-1\) by the simultaneous pair interchange. A reversed block of length \(a+1\) followed by a solution on the remainder works unless the remainder \(r=n-a-1\) has \(2a=r-1\). In that case \(n=3a+2\) with \(a\) even. For \(a>0\) take first the reversed block of size \(a+2\) with all consecutive pairs of ranks interchanged. Its first term is \(a\). The remainder \(2a\) admits the same start. The \(a=0\) case is increasing. These reductions prove the endpoint test.

A punctured word \(P(n,k)\) uses \(n\) distinct entries in \([0,n]\). The adjacent sums are all \(2j+1\) for \(0\le j<n\), except \(j=k\). Reflecting entries by \(x\mapsto n-x\) replaces \(k\) by \(n-1-k\). Reversing the path preserves \(k\).

Put \(n=l+r\), \(l,r>0\). In each row of the table append a second word increased by the indicated amount. Write \(a\) for the start and \(e\) for the end of the first word.

\[
\begin{array}{llll}
\text{first}&\text{second and start}&\text{shift}&\text{join index}\\
 F& F:a&l&l-1\\
 F&P(r,k-l):a,\ k\ge l&l&l-1\\
 P(l,k)&F:l-e&l+1&l\\
 F&F:a-1,\ k=l&l+1&l-1\\
 F&F:a+1,\ k=l-1&l+1&l
\end{array}
\] Here \(F\) denotes a full word of the indicated block size.

The first row gives a full word. All other rows give \(P(n,k)\). The coordinate intervals are disjoint, and the indicated index follows by adding the two entries of the new edge and using \(a+e=l-1\) for a full first word. The internal sum indices of the second word increase by the same amount as its entries.

\subsection{1. An endpoint of a punctured word}

For \(n\ge19\) we can prescribe the start \(a\) of \(P(n,k)\) whenever \[
              4\le a\le n-4,\qquad |2a-n|\ge11.                 \tag{1}
\] This holds for \textbf{every} \(k\). Use induction, with the finite base \(19\le n<100\) checked below. Reflect to make \(2a\le n-11\).

If \(n\ge3a+13\) and \(k\) is at least the least even integer greater than \(a\), remove a full prefix of that even size. The remaining size is at least \(2a+11\) and its required start is still \(a\). Apply induction and row two. The code can use any even prefix length greater than \(a\) up to \(\min(k,n-2a-11)\).

For \(k<a+4\) or \(k\ge n-a-4\), take \(l\) equal to \(a+4\) when \(a\ge16\), and \(2a+11\) otherwise, increasing by one if necessary to make \(n-l\) even. We have \(2l<n\), \(l\ge19\), and (1) at size \(l\) with start \(a\). In the first range use \(P(l,k)\) and row three. Its second start \(l-e\) belongs to \([0,l]\), so the larger even block accepts it. In the second range use a full prefix of size \(n-l\) followed by \(P(l,k-(n-l))\) in row two.

It remains that \[
        n\le3a+12,\qquad a+4\le k\le n-a-5.
\] Try the last two rows. If \(n\) is even, choose \(l\) even from \(k,k+1\), so both full words work. If \(n\) is odd, choose the odd block on the side with an even start. Both starts are in range. The only possible failures are as follows.

\begin{itemize}
\tightlist
\item
  For even \(a\), the first size is \(2a+1\), so \(k\in\{2a,2a+1\}\).
\item
  For odd \(a\), the second size is twice its start plus one, so \(k\in\{n-2a+1,n-2a-4\}\).
\end{itemize}

In the first case \(k\ge n-a-12\), and in the second \(k\le a+13\). Both require \(n\ge 3a+3\) by the remaining range. Since \(n\ge100\) and \(n\le3a+12\), we have \(a\ge30\). Repeat the construction of the preceding paragraph with \(l=a+14\) or \(a+15\) to make \(n-l\) even. Then \(2l<n\) and (1) still holds at size \(l\). This proves the claim.

\subsection{2. A full word with zero inside and both ends away from zero}

At every even \(s\ge20\) and every interior position, a full word can put zero there with \textbf{both ends at least 9}. The base through 36 is below. For \(s\ge38\), reverse the requested position if necessary to have it in \([1,s/2-1]\). Let \(t\) be the least even integer greater than \(s/2\). Apply induction to the first \(t\) positions. Its start \(z\) satisfies \[
             9\le z\le t-10\le s/2-8.
\] Thus the remaining even size \(s-t\) accepts \(z\) and row one applies. Undo the reversal. In particular at \(s\ge38\) the final start is either \(z\) or \(s-1-z\) in this display.

\subsection{3. Put zero at the required vertex}

For every interior index \(i\) and \(n\ge12\), we construct \(P(n,k)\) with entry zero at \(i\). For \(n\ge18\) both endpoints will be at least 6. The base is \(12\le n<76\). Reverse to make \(i\le(n-1)/2\). Put \[
    u=\max(\lfloor n/2\rfloor+1,i+2),
\] let \(w\) be the least integer at least \(u\) with \(n-w\) even, and let \(s\) be the least even integer at least \(u\).

If \(k<w\), take the inductive solution at size \(w\) and use row three. Indeed \(2w-n\le5\) and \(e\ge6\) give \(0\le w-e<n-w\). The new last entry is at least \(w+1\).

For \(k\ge w\), the first block will have even size \(s\). If \(k=s-1\) and \(i\) is even, reduce \(s\) by two. This adjustment is legal since \(w=u\) must be odd, and \(i\le u-2\) even implies \(i\le u-3\). After any adjustment we have \(s\ge38\), \(i\) interior, and for \(r=n-s\), \[
                         -1\le s-r\le5.
\] Use §2 on this first block. Its start \(a\) satisfies \(a\ge9\), \(r-a\ge5\) and \(|2a-r|\ge11\). In fact \(2z\le s-16\) whereas \(2(s-1-z)\ge s+14\).

If \(k\ge s\), use §1 for \(P(r,k-s)\) starting at \(a\), and row two. Otherwise \(k=s-1\), \(i\) is odd, and \(a\) is odd since entries alternate in parity. The start \(a+1\) for row five is in range, even and well away from the forbidden midpoint by the same bounds. Both constructions preserve the first endpoint and place the last well above 6. Undo the reversal if used.

Finally use \(k=n-b\) and change raw entries \(2x\) to \(x\) and \(2y+1\) to \(n-y\). These two maps are injective on disjoint sides of a cut. Each adjacent sum \(2j+1\) gives difference \(n-j\), proving the theorem in this range. At an endpoint, start at zero and follow the desired lengths in decreasing order with alternating signs starting positive. The lower partial sums strictly increase, the upper ones strictly decrease, and the two sets stay separated. The remaining small orders use the direct check below.

\subsection{Finite parts of the proof}

The 1,308 words have one base-36 digit per entry. Marker \(-1\) denotes a full word, otherwise the marker is \(k\). The constructor tries the displayed joins recursively on smaller sizes in the finite ranges, using the words and their reversals as seeds. The checker verifies the words individually and then checks \textbf{the entire output word} for each induction base, including all sums, endpoint conditions and the requested entry. No search failure is used in the proof.

\begin{itemize}
\tightlist
\item
  Section 1 covers 242,638 triples \((n,k,a)\).
\item
  Section 2 covers 234 interior positions.
\item
  Section 3 covers 137,376 triples \((n,k,i)\).
\end{itemize}

A separate direct check uses the physical labels at all 180,441 choices of \((n,b,i)\) through order 81, including the small orders through 11 where the code fills first one arm and then the other by finite search. Additional replays cover 5,000 larger inputs of each type and four orders above 100,000. These larger replays are not needed for induction.

\subsection{The exact exceptions to separation}

For the additional cut condition we obtain the following complete list, writing \((n,i)\) up to reversal and listing all forbidden \(b\): \[
(5,2):3,4,5;\quad (6,2):5;\quad
(7,2),(7,3):2,6;\quad (9,4):5.
\] Indeed, for each \(3\le n\le11\) try each maximum low rank from zero to \(n-1\). Starting from the left, append each unused label on the required side (low exactly at indices congruent to \(i\) modulo two), enforcing zero exactly at \(i\). Reject an extension if its new length is not among the still needed lengths, otherwise remove that length for this branch. Exhaustion at depth \(n\) gives exactly the list above (see check\_cut.py). Every separated solution has such a cut and appears on one branch. This finishes the cases \(10,11\) and proves sharpness.

The spare rank cannot always be forced to coincide with \(b\). With \((n,i,b)=(4,1,2)\) the word of labels \((4,0,3,2)\) works. Omitting rank two instead forces zero to meet four and either one or three. In the first case the last edge to three has length one or two, never three. In the second the last edge to one has length three or two, never one.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/paths-one-missing-length/tree/v1.0}{versioned repository} includes the source and replay instructions. Python verifies the finite bases used above. Lean checks the sum conversion and concatenation identities. The Lean checks cover individual steps only.
\section*{Research support}
I welcome support from AI research laboratories, particularly access to advanced models and computing time to extend this work and its formal verification.

\end{document}